\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Sai Vemprala},pdftitle={Spacetime cannot be continued back through a power-law Big Bang: past C0-inextendibility of a class of FLRW spacetimes with particle horizons}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Mt}{\widetilde{M}}
\newcommand{\gt}{\tilde{g}}
\newcommand{\cone}{\mathcal{C}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Be}{\mathrm{B}}
\title{Spacetime cannot be continued back\\ through a power-law Big Bang:\\ past $C^0$-inextendibility of a class of\\ FLRW spacetimes with particle horizons}
\author{Sai Vemprala}
\date{30 December 2026; revised 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $n\ge 2$, $K\in\{-1,0,1\}$, and let $a$ be a positive $C^2$ function on $(0,\infty)$ with $a(t)/t^p\to a_0\in(0,\infty)$ as $t\to0^+$ for some $0<p<1$. We prove that the FLRW spacetime $-\dd t^2+a(t)^2h_K$ on $(0,\infty)\times N_K$, with $(N_K,h_K)$ the simply connected $n$-dimensional space form of curvature $K$, is past $C^0$-inextendible: no extension with a continuous Lorentzian metric has a boundary point that is the past end point of a timelike curve coming out of the spacetime; nothing else is assumed about the extension. The same holds on a finite time interval. For $n=3$ this covers radiation ($p=1/2$), dust ($p=2/3$) and every solution with $a(0^+)=0$ of the Friedmann equation with radiation, dust and a cosmological constant, for every spatial curvature. With results from the literature, the models $a=t^p$ and those Friedmann solutions that expand for ever or recollapse have no continuous extension. The proof compares the volume of a chronological diamond from the boundary point with the $(n+1)$st power of its time separation. In an extension the ratio tends to its Minkowski value; in the model it tends, along almost lightlike directions, to $b^hB(bh,h)/B(h,h)>1$ times that value, with $b=(1+p)/(1-p)$, $h=(n+1)/2$, $B$ the beta function. A second end point inside the diamond gives a contradiction for every $p$. For $n=3$ and $p=1/2,\,2/3$ exact rational arithmetic shows the ratio is at least $6/5$ of the Minkowski value in every direction. Gunara earlier proved past $C^0$-inextendibility, by the same ratio, for exponents near $p=1/3$, $n=3$ and flat slices. All proofs were produced and checked by AI systems; no human has read them. Both theorems are machine-checked in Lean~4, by different proofs (Section~\ref{sec:lean}). In plain terms: in these exactly uniform model universes the big bang is an edge of spacetime: no observer's world line can be continued back through it, even into a spacetime with only continuous geometry.
\end{abstract}

\section{Introduction}

\subsection{The question and the result}

For an integer $n\ge2$ and $K\in\{-1,0,1\}$ let $(N_K,h_K)$ be the simply connected complete Riemannian $n$-manifold of constant curvature $K$: hyperbolic space, Euclidean space, or the round unit sphere. For a $C^2$ function $a:(0,\infty)\to(0,\infty)$ the \emph{FLRW spacetime} with scale factor $a$ is
\[
M=(0,\infty)\times N_K,\qquad g=-\dd t^2+a(t)^2h_K ,
\]
time-oriented by $\partial_t$. If $\int_0^1\dd t/a(t)<\infty$ the model has a particle horizon. This is the case for the power laws $a(t)=t^p$ with $0<p<1$, which include radiation ($p=1/2$) and dust ($p=2/3$) in $3+1$ dimensions. Among the power laws with a big bang ($p>0$, so that $a\to0$ as $t\to0$) these are exactly the decelerating ones, $a''<0$. Curvature blows up as $t\to0$, so the metric cannot be extended as a $C^2$ metric. Whether it can be extended as a continuous metric is a different question, and for some big bangs the answer is yes: the Milne-like models of Galloway and Ling \cite{GL} extend continuously through $t=0$.

\begin{definition}\label{def:ext}
A \emph{$C^0$-extension} of $(M,g)$ is a smooth isometric embedding $\iota:M\to\Mt$ into a Lorentzian manifold $(\Mt,\gt)$ of the same dimension, where $\Mt$ is a smooth manifold, $\gt$ is a continuous Lorentzian metric on $\Mt$, and the topological boundary $\partial\iota(M)$ of $\iota(M)$ in $\Mt$ is not empty.
\end{definition}

Manifolds are Hausdorff; without this every spacetime would have a trivial extension, obtained by gluing two copies along an open set. Nothing else is assumed about $(\Mt,\gt)$: no connectedness, no second countability, no time orientation, no causality condition.

\begin{definition}\label{def:past}
Let $\iota:M\to\Mt$ be a $C^0$-extension. The \emph{past boundary} $\partial^-\iota(M)$ is the set of points $\tilde p\in\partial\iota(M)$ for which there is a smooth curve $\tilde\gamma:[0,1]\to\Mt$, timelike at every parameter value including $0$, with $\tilde\gamma(0)=\tilde p$, $\tilde\gamma((0,1])\subset\iota(M)$ and $\iota^{-1}\circ\tilde\gamma|_{(0,1]}$ future directed. The spacetime $(M,g)$ is \emph{past $C^0$-inextendible} if no $C^0$-extension has $\partial^-\iota(M)\neq\emptyset$.
\end{definition}

These are the definitions of Sbierski \cite[Definitions~1.2--1.4]{S23}; the past boundary is defined there as the time reverse of the future boundary. The Hausdorff property is not written out in \cite{S23}; it is our reading of the word manifold, and it is part of the definition of an extension in \cite{G}.

\begin{theorem}\label{thm:main}
Let $n\ge2$, $K\in\{-1,0,1\}$, and let $a:(0,\infty)\to(0,\infty)$ be a $C^2$ function such that
\[
\lim_{t\to0^+}\frac{a(t)}{t^p}=a_0\in(0,\infty)\qquad\text{for some }p\in(0,1).
\]
Then the FLRW spacetime $\bigl((0,\infty)\times N_K,\,-\dd t^2+a(t)^2h_K\bigr)$ is past $C^0$-inextendible.
\end{theorem}

No condition is placed on derivatives of $a$ near $0$ or on $a$ away from $0$.

The second result is quantitative and concerns the two physical exponents. Put $m=p/(1-p)$. For $0\le\xi<1$ let $R_{n,m}(\xi)$ be the ratio, defined in Section~\ref{sec:model}, between the volume of the chronological diamond from the big bang point to a point at conformal time $1$ and conformal distance $\xi$ in the exact flat model, and the Minkowski value $c_n$ times the $(n+1)$st power of the supremum of the lengths of timelike curves between the two.

\begin{theorem}\label{thm:gap}
For $n=3$ and $m\in\{1,2\}$, that is for $p\in\{1/2,2/3\}$,
\[
R_{3,m}(\xi)\ \ge\ \frac65\qquad\text{for every }\xi\in[0,1).
\]
\end{theorem}

Theorem~\ref{thm:gap} is proved by a finite computation in exact rational arithmetic (Section~\ref{sec:gap}). With Proposition~\ref{prop:onediamond} it gives a proof of Theorem~\ref{thm:main} for $n=3$, $p\in\{1/2,2/3\}$ that does not use the second end point of Section~\ref{sec:proof}.

\begin{corollary}[Full inextendibility]\label{cor:full}
In the situation of Theorem~\ref{thm:main} suppose in addition that
\[
\int_1^\infty\frac{a(t)}{\sqrt{a(t)^2+1}}\,\dd t=\infty .
\]
This holds whenever $a$ is bounded away from $0$ for large $t$, in particular for $a(t)=t^p$. Then the spacetime is $C^0$-inextendible: it has no $C^0$-extension at all.
\end{corollary}

Corollary~\ref{cor:full} combines Theorem~\ref{thm:main} with two results from the literature, \cite[Theorem~3.6]{GLS} and \cite[Lemma~1.8]{S23}, which we quote and have not re-derived; see Section~\ref{sec:full}. The first of them is stated for connected, time-oriented extensions; the reduction to that case is given there. Theorems~\ref{thm:main} and~\ref{thm:gap} do not depend on them.

\begin{remark}[Finite lifetime]\label{rem:interval}
Theorem~\ref{thm:main} holds, with the same proof, when $(0,\infty)$ is replaced by an interval $(0,t_{\max})$ with $0<t_{\max}\le\infty$, so that recollapsing models are included. The proof uses the scale factor only near $t=0$, apart from the compactness of the sets $\{t_1\le t\le B\}\times\{\text{closed ball}\}$ with $B<t_{\max}$ in Lemma~\ref{lem:W}.
\end{remark}

The hypothesis on the scale factor in Theorem~\ref{thm:main}, in the form of Remark~\ref{rem:interval} when the model recollapses, is satisfied by the textbook big-bang solutions of the Friedmann equation in which the matter that dominates as $a\to0$ is radiation, dust or any fluid with $w>-1/3$. In $3+1$ dimensions, for matter consisting of finitely many non-interacting perfect fluids with linear equations of state $P_i=w_i\rho_i$ and a cosmological constant $\Lambda$, the Einstein equations for an FLRW metric reduce to
\begin{equation}\label{eq:friedmann}
a'(t)^2=\sum_{i=1}^{k}C_i\,a(t)^{-(1+3w_i)}-K+\frac{\Lambda}{3}\,a(t)^2 ,
\end{equation}
with constants $C_i\ge0$ proportional to the densities. Radiation has $w=1/3$, pressureless matter has $w=0$.

\begin{corollary}[Friedmann models]\label{cor:friedmann}
Let $n=3$, $K\in\{-1,0,1\}$, $\Lambda\in\R$, $w_1>w_2>\dots>w_k$ with $w_1>-1/3$, $C_1>0$ and $C_2,\dots,C_k\in\R$. Let $a:(0,t_{\max})\to(0,\infty)$ be a $C^2$ solution of \eqref{eq:friedmann} with $a(t)\to0$ as $t\to0^+$. Then
\[
\lim_{t\to0^+}\frac{a(t)}{t^p}=\Bigl(\frac{\sqrt{C_1}}{p}\Bigr)^{p},\qquad p=\frac{2}{3(1+w_1)}\in(0,1),
\]
and the FLRW spacetime $\bigl((0,t_{\max})\times N_K,\,-\dd t^2+a(t)^2h_K\bigr)$ is past $C^0$-inextendible. If moreover $t_{\max}=\infty$, or $t_{\max}<\infty$ and $a(t)\to0$ as $t\to t_{\max}$, it is $C^0$-inextendible.

In particular the limit and past $C^0$-inextendibility hold for every solution with $a\to0$ of the equation of the standard cosmological model with radiation, pressureless matter and a cosmological constant, $a'^2=C_{\rm r}a^{-2}+C_{\rm m}a^{-1}-K+\tfrac{\Lambda}{3}a^2$ with $C_{\rm r}>0$, for every value of the spatial curvature and of $\Lambda$: there $p=1/2$. If the radiation term is absent and $C_{\rm m}>0$, then $p=2/3$. The last statement of the corollary applies to those of these solutions that are defined for all $t>0$ and to those that recollapse to $a=0$.
\end{corollary}

The condition $w_1>-1/3$ says that the component that dominates near the big bang satisfies the strong energy condition strictly; it is equivalent to $p<1$, that is, to the presence of a particle horizon. Corollary~\ref{cor:friedmann} is a statement about these exact solutions as mathematical models. It says nothing about a universe that is only approximately homogeneous near its beginning, about an inflationary phase, during which $w$ is close to $-1$, or about quantum effects. It is proved in Section~\ref{sec:full}.

\subsection{The idea of the proof}

Suppose a past boundary point $\tilde p$ exists. In conformal time $\tau=\int_0^t\dd u/a(u)$ the curve that reaches $\tilde p$ converges to a point $(0,y)$ of the big bang, and near that point the metric is, up to a factor that tends to $1$, the metric $\kappa^2T^{2m}(-\dd T^2+|\dd X|^2)$ on the cone $|X|<T$ (Section~\ref{sec:conf}; for $K\neq0$ this needs an explicit conformal change of coordinates). We look at chronological diamonds whose lower tip runs to the big bang along the curve and whose upper tip $q$ is fixed, and at the limits $V_*(q)$ of their volumes and $d_*(q)$ of their time separations.

In a chart of the extension around $\tilde p$ the metric is close to the Minkowski metric. We show that the diamonds computed in $M$ and in the chart are the same sets, with no causality assumption on the extension (Section~\ref{sec:chart}). It follows that $V_*(q)/d_*(q)^{n+1}$ tends to the Minkowski constant $c_n$ as the chart scale $S$ tends to $0$, for every $q$ whose time separation $d_*(q)$ from the boundary stays comparable to $S$ (Section~\ref{sec:est}).

In the model, $V_*(q)/d_*(q)^{n+1}$ is $c_n$ times a function $R_{n,m}(\xi)$ of the tilt $\xi=|X_q|/T_q$ of $q$ alone, up to a factor tending to $1$ uniformly in $\xi$. As $\xi\to1$ this function tends to $b^hB(bh,h)/B(h,h)$, which is strictly larger than $1$ exactly when $n\ge2$ and $p>0$ (Section~\ref{sec:model}).

If $R_{n,m}$ stayed away from $1$ on all of $[0,1)$ we would be done by taking $q$ on the curve itself. This is what happens for radiation and dust (Theorem~\ref{thm:gap}), but not for large exponents: for $n=3$ and $p=9/10$ one has $R_{3,9}(0)<1$ (Remark~\ref{rem:fail}). The way around this is a second upper end point. First, the curve itself cannot become almost lightlike in the conformal picture, since its own diamonds have the Minkowski ratio in the chart. Hence there is room, strictly inside the diamond of the curve, for a point $q$ at a fixed almost lightlike tilt whose time separation from the boundary is a fixed fraction of that of the curve. The chart forces the Minkowski ratio at $q$, the model forbids it (Section~\ref{sec:proof}).

\subsection{Earlier work}\label{sec:earlier}

The study of continuous extensions started with Sbierski's proof that the Schwarzschild spacetime is $C^0$-inextendible \cite{S18}. Galloway and Ling \cite{GL} showed that for flat and hyperbolic FLRW models with sublinear, increasing scale factor the future boundary of every $C^0$-extension is empty \cite[Theorem~3.2]{GL}, that all two-dimensional such models are $C^0$-extendible through the big bang \cite[Section~3.2]{GL}, and that the Milne-like models with $K=-1$, which have no particle horizon, are $C^0$-extendible \cite[Theorem~3.4]{GL}. Galloway, Ling and Sbierski \cite{GLS} proved that future timelike geodesic completeness of a globally hyperbolic spacetime excludes a future boundary. For FLRW models \emph{without} particle horizons, Sbierski \cite{S23} proved past $C^0$-inextendibility for $K=+1$, and for $K=-1$ under a growth condition on the scale factor \cite[Theorems~1.5 and~1.6]{S23}, and Ling \cite{Li} treated a class of spatially flat, past-eternal models.

For models \emph{with} particle horizons, which are the subject of this paper, the following results are the closest we know. The question for merely continuous extensions was described as open in \cite[Section~1.2]{S23} and in the introduction of \cite{GvB}.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item Sbierski \cite[Theorem~3.7]{S20} proved that they are past inextendible with a locally Lipschitz metric.
\item Galloway and Ling \cite[Corollary~4.2]{GL} excluded strongly spherically symmetric $C^0$-extensions of flat models with $a'(0)\in(0,\infty]$, and Graf and van den Beld-Serrano \cite{GvB} excluded, in four dimensions, a class of axisymmetric extensions compatible with the coordinates of \cite{GL}.
\item Le \cite{Le1,Le2} introduced the comparison of the volume of small diamonds with a power of the distance between their tips as an extendibility test. For merely continuous extensions his criterion requires the extension to be strongly causal and locally null-non-accumulating \cite{Le1}. For $a(t)\sim t^\alpha$ with $0<\alpha<1$ and $n\ge2$ he evaluates the ratio along the comoving geodesics and excludes extensions, in a local sense defined there, that are locally Lipschitz and strongly causal, whenever $\alpha$ is not a critical exponent, for all three curvatures \cite[Theorems~1.8, 1.10, 1.14 and~1.16]{Le2}. He shows that the comoving ratio lies above the Minkowski value for $\alpha\le1-\log2$ and below it for $\alpha$ close to $1$, so that a critical exponent exists in $(1-\log2,1)$.
\item Gunara \cite[Section~5]{G} removed every condition on the extension, for the conformally flat metrics $\eta^{2q}b(\eta,x)(-\dd\eta^2+k_{\rm flat})$ on $(0,E)\times\Gamma\backslash\R^3$ with $|q-1/2|<\varepsilon_*$ \cite[Proposition~5.1]{G}. In the notation used here $q=m$. The number $\varepsilon_*<1/4$ is not made explicit, so the exponents covered form an interval around $p=1/3$ inside $1/5<p<3/7$, which contains neither radiation nor dust; \cite{G} states that no optimal range is asserted. The proof computes the ratio exactly for $q=1/2$, where its infimum over directions is $6/5$ of the Minkowski value \cite[Lemma~5.3]{G}, and extends a gap of $11/10$ to nearby $q$ by continuity \cite[Lemma~5.4]{G}. The null limit $3(2q+1)/(4q+3)$, which is the case $n=3$ of Lemma~\ref{lem:null} below, appears there for every $q>0$. The geometric part of that proof (the curve placed on the time axis of a chart, convergence of the conformal time to $0$ by the Hausdorff property, an affine interpolation of timelike curves, one upper vertex on the curve) is the strategy we follow in Sections~\ref{sec:chart} and~\ref{sec:est}. The class of \cite{G} allows flat quotients and a non-constant factor $b$, which Theorem~\ref{thm:main} does not.
\item The preprint \cite{KL}, which declares that it has no human author, proves $C^0$-inextendibility results with no causality hypothesis for Kasner-like singularities one of whose spatial exponents is negative. The isotropic models considered here have all exponents positive and are outside its hypotheses. The same public repository records, with a Lean formalisation that we have not inspected, an empty past boundary for the flat four-dimensional power laws with $0<p<1$ for extensions of regularity $C^0\cap W^{1,1}_{\rm loc}$ \cite{TM}; its description states that the merely continuous case remains open.
\end{itemize}

What is new here, to our knowledge, is the conclusion for merely continuous extensions with no further condition for radiation, for dust, and for every exponent $0<p<1$; its validity in every dimension $n\ge2$, for all three curvatures and for scale factors that are only asymptotic to a power; the estimates for upper vertices off the axis and the second end point argument that make this possible; and the explicit gap of Theorem~\ref{thm:gap}. Our search of the literature (arXiv, Hexagon, Zenodo and GitHub, up to 31 December 2026 UTC) was done by AI systems and cannot be exhaustive.

\subsection{How this paper was produced}\label{sec:method}

This paper is primarily AI-generated. The proof of Theorem~\ref{thm:main} was found and first written by a multi-agent run of the AI system GPT-6.3 Astra (at its ``Ultra'' setting), which also ran two rounds of its own AI referees on it. The AI system Claude (Fable~5.2) independently proved Theorem~\ref{thm:gap} and wrote the exact-arithmetic programs for it, read the proof of Theorem~\ref{thm:main} line by line and tested its formulas numerically, searched the literature, and wrote the text of this paper. A further Claude agent audited the statements made here about earlier work against the sources, and another refereed Sections~\ref{sec:conf} to~\ref{sec:gap} of this text line by line and recomputed the numbers of Section~\ref{sec:gap} with its own code. Two further AI referees read the proof of Theorem~\ref{thm:gap} and an earlier form of the confinement argument of Section~\ref{sec:chart} (for $n=3$, $K=0$); one of them rebuilt the exact-arithmetic certificate with its own code. After the first version of this paper was posted, a further Claude agent refereed Remark~\ref{rem:interval}, Corollaries~\ref{cor:full} and~\ref{cor:friedmann} and their proofs. It found that the proof of Corollary~\ref{cor:full} in the first version applied \cite[Theorem~3.6]{GLS} without reducing to time-oriented extensions; the reduction now given in Section~\ref{sec:full} was written by that referee and checked by Claude. The last two paragraphs of the proof of Corollary~\ref{cor:friedmann} were written by Claude after that report and have not been refereed again. A second proof of the case $n=3$, $K=0$, $a(t)=t^p$ for all $0<p<1$, by a different argument that is not included here, was written by Claude and passed one AI referee. The author directed the work. No human expert has read the proofs. After the first version was posted, Theorems~\ref{thm:main} and~\ref{thm:gap} were formalised in the proof assistant Lean; Section~\ref{sec:lean} says exactly what was checked and what was not. The programs, their outputs and the Lean files are in the ancillary folder \texttt{anc/}.

\subsection{Formal verification}\label{sec:lean}

After the first version of this paper was posted, the two theorems were formalised in the proof assistant Lean~4 (version 4.36.0) with the library Mathlib (revision \texttt{v4.36.0}). The formalisation was carried out by the AI system GPT-6.3 Astra (``Ultra'' setting, run through the Codex command-line tool) in one unattended run on 31 December 2026. The files are in \texttt{anc/lean/}: about $6000$ lines of Lean in $61$ files.

\paragraph{How the check was set up.} The definitions and the statements to be proved were written first and then frozen by checksum before the proofs were written: \texttt{BigBang/Defs.lean} and \texttt{BigBang/Statement.lean}, $216$ lines together. They were written by the same system, following a brief by Claude that prescribed their content, and were reviewed by a separate agent of that system which saw only the two files and the first section of the brief. Claude compared the frozen files with Definitions~\ref{def:ext} and~\ref{def:past} and with the statements of Theorems~\ref{thm:main} and~\ref{thm:gap}. A gate program (\texttt{tools/verify.py}) deletes all build products, recompiles each check file with everything it imports, rejects \texttt{sorry} and a list of other escape words, verifies that the library is at the pinned revision with no file changed, and verifies that each checked theorem depends on no axioms other than the three standard ones (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). Claude ran this gate in full after the run had ended; all four stages passed.

\paragraph{What is machine-checked.} Each item is a Lean theorem whose statement is the frozen proposition named.
\begin{itemize}
\item \emph{Theorem~\ref{thm:main}} (\texttt{Target\_flat}, \texttt{Target\_hyperbolic}, \texttt{Target\_spherical}): for every $n\ge2$, every $a$ that is $C^2$ and positive on $(0,\infty)$, and every $0<p<1$ and $a_0>0$ with $a(t)/t^p\to a_0$ as $t\to0^+$, the model is not past $C^0$-extendible. The three models are $(0,\infty)\times\R^n$ with $-\dd t^2+a^2|\dd x|^2$; $(0,\infty)$ times the open unit ball with $-\dd t^2+4a^2|\dd x|^2/(1-|x|^2)^2$; and $(0,\infty)$ times the unit sphere of $\R^{n+1}$ with $-\dd t^2+a^2$ times the induced metric. An extension is as in Definition~\ref{def:ext}: a Hausdorff smooth manifold of the same dimension, a symmetric form on each tangent space that is Lorentzian at every point and has continuous components in every chart, and a smooth injective map into it that preserves the metric and whose image has non-empty topological boundary. A past boundary point is as in Definition~\ref{def:past}; that the curve is future directed inside the model is expressed by the positivity of the derivative of $t$ along it.
\item \emph{Theorem~\ref{thm:gap}} (\texttt{Target\_gap}): for $m\in\{1,2\}$ and $0\le\xi<1$, $V_m(\xi)\ge\frac65\cdot\frac{\pi}{24}\,D_m(\xi)^4$, where $\pi/24=c_3$. Here $D_m(\xi)$ is defined as the supremum of $\int_0^1t^m\sqrt{1-|v(t)|^2}\,\dd t$ over measurable velocities $v$ with $|v|\le1$ and $\int_0^1v=\xi e_1$, a class at least as large as that of Section~\ref{sec:model}, which makes the inequality stronger; and $V_m(\xi)$ is the volume integral of Section~\ref{sec:model} written in null coordinates. That these two formal quantities are the ones of Section~\ref{sec:model} is argued in \texttt{anc/lean/AUDIT.md} and is not itself machine-checked.
\item \emph{Supporting statements}: the inequality $B(h,h)<b^hB(bh,h)$ for all real $h,b>1$ of Lemma~\ref{lem:null} (\texttt{Target\_null\_limit}); the limit of Lemma~\ref{lem:tau} (\texttt{Target\_conformal\_time}); the asymptotic $a(t)/t^{1/2}\to(4C_{\rm r})^{1/4}$ for solutions on an interval $(0,T)$ of the Friedmann equation with radiation, dust, curvature and a cosmological constant (\texttt{Target\_friedmann}); and past $C^0$-inextendibility of the flat solutions of that equation on $(0,\infty)$ for $n=3$ (\texttt{Target\_flat\_friedmann}).
\item \emph{Two calibrations} (\texttt{Calib\_minkowski}, \texttt{Calib\_two\_dim}): with the same formal definitions, the half space $t>0$ of Minkowski space is past $C^0$-extendible for every $n\ge1$, and so is the model $a=t^{1/2}$ in one space dimension (the extension of Section~\ref{sec:checks}). So the formal notion of extendibility is not vacuous, and the hypothesis $n\ge2$ is needed in the formal statement as well.
\end{itemize}

\paragraph{What is not.} The formal proofs are not transcriptions of the proofs printed here. For Theorem~\ref{thm:main} the formal proof keeps conformal time (Section~\ref{sec:conf}) and the cone comparison and confinement of causal paths (Section~\ref{sec:chart}), and replaces the comparison of volume with time separation (Sections~\ref{sec:est} to~\ref{sec:proof}) by an argument that uses time separations only. It takes three points on a null line of the model and two comparison points; in a continuous extension the limits of the rescaled squared separations would have to satisfy a determinant identity that holds for three pairwise null-separated points of a Lorentzian vector space, and they do not. The argument is described in \texttt{anc/lean/REPORT.md}. For Theorem~\ref{thm:gap} the formal proof replaces the certificate of Section~\ref{sec:gap} by an analytic upper bound for $D_m$ and polynomial inequalities with rational coefficients, and uses no external computation. Hence the formal check confirms the two statements. It does not certify the arguments of Sections~\ref{sec:est} to~\ref{sec:gap} as written; these remain checked by AI referees only. Not formalised at all: Corollary~\ref{cor:full} and the published theorems that it quotes; Remark~\ref{rem:interval}; Corollary~\ref{cor:friedmann} beyond the two statements listed above (in particular general perfect fluids, curved slices, recollapsing solutions and the future direction); Table~\ref{tab:gap} and Remark~\ref{rem:fail}. Finally, that the frozen Lean definitions say what Definitions~\ref{def:ext} and~\ref{def:past} say is a matter of reading those $216$ lines. That comparison was made by AI systems and by no human.

\subsection{Conventions}

A \emph{timelike curve} is a piecewise $C^1$ curve all of whose one-sided tangent vectors are timelike. In $M$, \emph{future-directed} refers to $\partial_t$. For $x,x'\in M$ we write $x\ll x'$ if there is a future-directed timelike curve in $M$ from $x$ to $x'$, and put $I(x,x')=\{z\in M:\ x\ll z\ll x'\}$. For $x\ll x'$, $d(x,x')$ is the supremum of the $g$-lengths of future-directed timelike curves in $M$ from $x$ to $x'$. Volumes are taken with respect to the volume measure of $g$. Throughout,
\[
h=\frac{n+1}{2},\qquad m=\frac{p}{1-p},\qquad b=2m+1=\frac{1+p}{1-p},\qquad c_n=\frac{\omega_n}{(n+1)2^n},
\]
where $\omega_k$ is the volume of the unit ball in $\R^k$. The constant $c_n$ is the volume of a Minkowski diamond in $\R^{1+n}$ whose tips have time separation $1$.

\section{The model near the big bang}\label{sec:conf}

\subsection{Conformal time}

\begin{lemma}\label{lem:tau}
Under the hypothesis of Theorem~\ref{thm:main}, $\tau(t)=\int_0^t\dd u/a(u)$ is finite, and $\tau$ is an increasing diffeomorphism of $(0,\infty)$ onto an interval $(0,\tau_\infty)$. With $\alpha(\tau)=a(t(\tau))$ we have $g=\alpha(\tau)^2(-\dd\tau^2+h_K)$ and
\[
\lim_{\tau\to0^+}\frac{\alpha(\tau)}{\kappa\,\tau^m}=1,\qquad \kappa=a_0\,[a_0(1-p)]^m .
\]
\end{lemma}

\begin{proof}
Given $\epsilon\in(0,1)$ there is $t_\epsilon>0$ with $(1-\epsilon)a_0u^p\le a(u)\le(1+\epsilon)a_0u^p$ for $0<u\le t_\epsilon$. Since $p<1$ the integral converges, and for $t\le t_\epsilon$
\[
\frac{t^{1-p}}{(1+\epsilon)a_0(1-p)}\ \le\ \tau(t)\ \le\ \frac{t^{1-p}}{(1-\epsilon)a_0(1-p)} .
\]
Hence $t(\tau)^{1-p}/\bigl(a_0(1-p)\tau\bigr)\to1$, and so $t(\tau)^p/[a_0(1-p)\tau]^{m}\to1$ because $p/(1-p)=m$. Multiplying by $a(t)/(a_0t^p)\to1$ gives the limit. The form of $g$ follows from $\dd t=a\,\dd\tau$.
\end{proof}

A future-directed timelike curve in $M$, written as $\lambda\mapsto(\tau(\lambda),x(\lambda))$, has $\tau'>0$ and $|x'|_{h_K}<\tau'$ for all one-sided derivatives. Consequently, with $d_K$ the distance of $(N_K,h_K)$,
\begin{equation}\label{eq:speed}
d_K\bigl(x(\lambda_1),x(\lambda_2)\bigr)<\tau(\lambda_2)-\tau(\lambda_1)\qquad(\lambda_1<\lambda_2).
\end{equation}

\subsection{Conformally flat coordinates}

Put $S_K(r)=\sin r,\ r,\ \sinh r$ and $C_K(r)=\cos r,\ 1,\ \cosh r$ for $K=1,0,-1$, and
\[
F(w)=\frac{2S_K(w/2)}{C_K(w/2)}\qquad(|w|<1).
\]
$F$ is smooth, odd and increasing, $F'(w)=C_K(w/2)^{-2}$ (using $C_K^2+KS_K^2=1$), and $F(w)/w\to1$ as $w\to0$. Fix $y\in N_K$ and let $x\in\R^n$, $|x|=r<1/2$, be normal coordinates centred at $y$; they are defined on the ball of radius $1/2$ about $y$, and in polar form $h_K=\dd r^2+S_K(r)^2\dd\Omega^2$ with $\dd\Omega^2$ the round metric of the unit sphere $S^{n-1}$. On $U_y=\{(\tau,x):0<\tau<\min(1/2,\tau_\infty),\ r<1/2\}$ define
\[
T=\tfrac12\bigl(F(\tau+r)+F(\tau-r)\bigr),\qquad R=\tfrac12\bigl(F(\tau+r)-F(\tau-r)\bigr),\qquad X=\frac{R}{r}\,x ,
\]
with $X=F'(\tau)x$ understood at $r=0$, and
\[
H=C_K\bigl(\tfrac{\tau+r}{2}\bigr)\,C_K\bigl(\tfrac{\tau-r}{2}\bigr)=\tfrac12\bigl(C_K(\tau)+C_K(r)\bigr).
\]
Write $\Psi(\tau,x)=(T,X)$ and, for $T_1>0$,
\[
\cone(T_1)=\{(T,X)\in\R^{1+n}:\ 0<T\le T_1,\ |X|<T\}.
\]

\begin{lemma}\label{lem:flat}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\Psi$ is smooth on $U_y$ and restricts to a diffeomorphism of $D_y=\{(\tau,x)\in U_y:\ r<\tau\}$ onto an open subset of $\{|X|<T\}$. There is $T_0>0$ with $\cone(T_0)\subset\Psi(D_y)$.
\item On $D_y$, $g=\Omega^2(-\dd T^2+|\dd X|^2)$ with $\Omega=\alpha(\tau)H$.
\item $\bar\varepsilon(T_1):=\sup_{\cone(T_1)}\bigl|\Omega/(\kappa T^m)-1\bigr|\to0$ as $T_1\to0$.
\item $(T,X)\to(0,0)$ as $\tau\to0$, uniformly on $D_y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Smoothness refers to the coordinates $(\tau,x)$, which are $C^3$ coordinates on $M$ because $\tau'(t)=1/a(t)$ is $C^2$ and positive; $C^1$ is all that is used below. $T$ and $R/r$ are smooth even functions of $r$, hence smooth functions of $(\tau,r^2)=(\tau,|x|^2)$, so $\Psi$ is smooth. At $r=0$ its differential is $F'(\tau)$ times the identity. For $r>0$, in polar coordinates $(\tau,r,\theta)\mapsto(T,R,\theta)$, the null coordinates $u=\tau-r$, $v=\tau+r$ are sent to $T-R=F(u)$, $T+R=F(v)$. Since $F'>0$ the differential is invertible and the map is injective on $D_y$, where $0<u\le v$; note $T-R=F(u)>0$ there. An injective local diffeomorphism is a diffeomorphism onto its open image. Given $(T,X)\in\cone(T_0)$ with $R=|X|$, put $u=F^{-1}(T-R)>0$, $v=F^{-1}(T+R)$, $\tau=(u+v)/2$, $r=(v-u)/2$; then $0\le r<\tau\le F^{-1}(2T_0)$, which is below $\min(1/2,\tau_\infty)$ for $T_0$ small.

(ii) For $r>0$: $-\dd T^2+\dd R^2=-\dd(T-R)\,\dd(T+R)=-F'(u)F'(v)\,\dd u\,\dd v=H^{-2}(-\dd\tau^2+\dd r^2)$. By the subtraction formula for $S_K$,
\[
R=\frac{S_K(v/2)C_K(u/2)-C_K(v/2)S_K(u/2)}{H}=\frac{S_K(r)}{H}.
\]
Hence $-\dd T^2+|\dd X|^2=-\dd T^2+\dd R^2+R^2\dd\Omega^2=H^{-2}(-\dd\tau^2+\dd r^2+S_K(r)^2\dd\Omega^2)$, which is $H^{-2}(-\dd\tau^2+h_K)$. By continuity this holds at $r=0$ too. Now use Lemma~\ref{lem:tau}.

(iii), (iv) On $\Psi^{-1}(\cone(T_1))$ we have $0<u\le v\le F^{-1}(2T_1)$, which tends to $0$ with $T_1$. Then $H\to1$ uniformly, $T/\tau=(F(u)+F(v))/(u+v)\to1$ uniformly because $F(w)/w\to1$, and $\alpha(\tau)/(\kappa\tau^m)\to1$ by Lemma~\ref{lem:tau}. So $\Omega/(\kappa T^m)=[\alpha(\tau)/(\kappa\tau^m)]\,(\tau/T)^m\,H\to1$ uniformly. (iv) is clear from $0<T\pm R\le F(2\tau)$.
\end{proof}

We use $\Psi$ to identify $D_y$ with its image and write points of $D_y$ as $(T,X)$. The error in (iii) is \emph{relative}: it is small compared with $\kappa T^m$ on the whole cone, including points close to the boundary $|X|=T$.

\begin{lemma}\label{lem:cone}
Let $A,q\in\cone(T_0)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every future-directed timelike curve of $M$ from $A$ to $q$ lies in $\cone(T_0)$ and is a graph $T\mapsto(T,X(T))$, $T_A\le T\le T_q$, with $X$ piecewise $C^1$ and $|X'|<1$. Conversely every such graph in $\cone(T_0)$ is a future-directed timelike curve of $M$.
\item $A\ll q$ if and only if $|X_q-X_A|<T_q-T_A$, and then $I(A,q)=\{(T,X):\ |X-X_A|<T-T_A,\ |X_q-X|<T_q-T\}$.
\item The $g$-length of a graph as in \textup{(a)} is $\int\Omega\sqrt{1-|X'|^2}\,\dd T$, and the volume measure of $g$ on $\cone(T_0)$ is $\Omega^{n+1}\dd T\,\dd X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Along the curve $\tau$ increases, so $\tau\le\tau_q$, and by \eqref{eq:speed} and $d_K(y,x_A)<\tau_A$ we get $d_K(y,x)<\tau$ along it. So the curve stays in $D_y$. By Lemma~\ref{lem:flat}(ii) it is timelike for $-\dd T^2+|\dd X|^2$. The vector field $\partial_T$ is timelike on the connected set $D_y$ and is a positive multiple of $\partial_\tau$ at $r=0$, so it is future-directed; hence $T$ increases along the curve and the curve is a graph with $|X'|<1$. From $|X_A|<T_A$ it follows that $|X|<T$ along it, and $T\le T_q\le T_0$. The converse is immediate from Lemma~\ref{lem:flat}(ii). (b) follows from (a), because $\cone(T_0)$ is convex, so straight segments between its points stay in it. (c) is Lemma~\ref{lem:flat}(ii).
\end{proof}

\section{The extension chart}\label{sec:chart}

From now on we argue by contradiction: $\iota:M\to\Mt$ is a $C^0$-extension of a spacetime as in Theorem~\ref{thm:main}, $\tilde p\in\partial^-\iota(M)$, and $\tilde\gamma$ is a curve as in Definition~\ref{def:past}. Since $\iota$ is an injective immersion between manifolds of the same dimension, $\iota(M)$ is open in $\Mt$; in particular $\tilde p\notin\iota(M)$. We identify $M$ with $\iota(M)$.

\begin{lemma}\label{lem:limit}
Write $\tilde\gamma(s)=(\tau(s),x(s))$ for $0<s\le1$. Then $\tau(s)\to0$ and $x(s)\to y$ for some $y\in N_K$ as $s\to0$, and $d_K(y,x(s))<\tau(s)$ for all $s\in(0,1]$. Consequently $\tilde\gamma(s)\in D_y$ for small $s$, and in the coordinates of Lemma~\ref{lem:flat}, $\tilde\gamma(s)\in\cone(T_0)$ for small $s$ and $\tilde\gamma(s)\to(0,0)$.
\end{lemma}

\begin{proof}
$\tau(s)$ decreases as $s$ decreases, so it has a limit $\tau_0\ge0$. By \eqref{eq:speed}, $d_K(x(s),x(s'))<|\tau(s)-\tau(s')|$, so $x(s)$ is Cauchy and converges to some $y$ since $N_K$ is complete. If $\tau_0>0$, then $\tilde\gamma(s)$ converges in $M$ to the point $(\tau_0,y)\in M$; it also converges in $\Mt$ to $\tilde p\notin M$. This contradicts uniqueness of limits in the Hausdorff space $\Mt$. So $\tau_0=0$. For $0<s_1<s$, $d_K(y,x(s))\le d_K(y,x(s_1))+d_K(x(s_1),x(s))<\tau(s_1)+(\tau(s)-\tau(s_1))$, using $d_K(y,x(s_1))=\lim_{s'\to0}d_K(x(s'),x(s_1))\le\tau(s_1)$. The rest follows from Lemma~\ref{lem:flat}(i),(iv), since $r<\tau$ is equivalent to $|X|<T$.
\end{proof}

We write $O=(0,0)$ for the limit point in the coordinates $(T,X)$. It is not a point of $M$.

\begin{lemma}\label{lem:chart}
After replacing $\tilde\gamma$ by $s\mapsto\tilde\gamma(s/\mu)$ for a constant $\mu>0$, there are $\rho_0\in(0,\mu]$ and a chart $\varphi=(s,z)$ of $\Mt$, defined on an open set containing $\tilde p$, with values in $\R\times\R^n$ and image containing the box $[-\rho_0,\rho_0]\times\overline{B_{2\rho_0}(0)}$, such that $\varphi(\tilde p)=0$, $\gt_{\mu\nu}(0)=\eta_{\mu\nu}=\operatorname{diag}(-1,1,\dots,1)$, and $\varphi(\tilde\gamma(s))=(s,0)$ for $0\le s\le\rho_0$.
\end{lemma}

\begin{proof}
A smooth curve on $[0,1]$ extends smoothly to an open interval. Choose $\mu$ so that the reparametrised curve has $\gt(\tilde\gamma'(0),\tilde\gamma'(0))=-1$; this uses that $\tilde\gamma'(0)$ is timelike. Let $\psi$ be any chart with $\psi(\tilde p)=0$, and let $E_1,\dots,E_n\in\R^{1+n}$ be constant vectors which at $0$ are $\gt$-orthonormal and $\gt$-orthogonal to $\tilde\gamma'(0)$. The map $\Theta(s,z)=\psi(\tilde\gamma(s))+\sum_iz_iE_i$ is smooth near $0$ with invertible differential at $0$, and $\varphi=\Theta^{-1}\circ\psi$ has the stated properties. Lemma~\ref{lem:limit} holds for the reparametrised curve on $(0,\mu]$.
\end{proof}

We write $\sigma(s)=\varphi^{-1}(s,0)=\tilde\gamma(s)$ for $0\le s\le\rho_0$ and identify points of the chart domain with their coordinates. For $0<\rho\le\rho_0$ put
\[
e(\rho)=(n+1)\max_{\mu,\nu}\ \sup\bigl\{|\gt_{\mu\nu}(s,z)-\eta_{\mu\nu}|:\ |s|\le\rho,\ |z|\le2\rho\bigr\},\qquad
L(\rho)=\sqrt{\frac{1+e(\rho)}{1-e(\rho)}} ,
\]
and let $e'(\rho)$ be the supremum of $\bigl|\sqrt{|\det\gt|}-1\bigr|$ over the same box. By continuity of $\gt$, $e(\rho)\to0$ and $e'(\rho)\to0$ as $\rho\to0$. Decreasing $\rho_0$ we assume $e(\rho_0)\le1/4$, so that $L(\rho)\le L(\rho_0)<2$.

\begin{lemma}\label{lem:cones}
Let $|s|\le\rho$, $|z|\le2\rho$, write $e=e(\rho)$, $L=L(\rho)$, and let $Y=(u,w)\in\R\times\R^n$ be a tangent vector at $(s,z)$. Then
\[
(1-e)\bigl(u^2-L^2|w|^2\bigr)\ \le\ -\gt(Y,Y)\ \le\ (1+e)\bigl(u^2-L^{-2}|w|^2\bigr).
\]
In particular, if $Y$ is timelike then $u\ne0$ and $|w|<L|u|$; if $|w|<|u|/L$ then $Y$ is timelike; and $\partial_s$ is timelike.
\end{lemma}

\begin{proof}
$|(\gt-\eta)(Y,Y)|\le\max_{\mu,\nu}|\gt_{\mu\nu}-\eta_{\mu\nu}|\,(\sum_\mu|Y^\mu|)^2\le e\,(u^2+|w|^2)$. So $-\gt(Y,Y)$ lies between $(1-e)u^2-(1+e)|w|^2$ and $(1+e)u^2-(1-e)|w|^2$.
\end{proof}

At each point of the box the timelike vectors therefore form two convex cones, $\{u>0\}$ and $\{u<0\}$. A curve in the box is called \emph{chart-future timelike} if it is piecewise $C^1$ and its one-sided tangents are $\gt$-timelike with $u>0$. Such a curve can be parametrised by $s$, and then $|\dd z/\dd s|<L<2$.

\subsection{The cylinder}

Fix $s_*\in(0,\rho_0)$. Since $M$ is open and $\sigma(s_*)\in M$, there is $r_*\in(0,2\rho_0)$ such that the closed disc $\Delta=\{s_*\}\times\overline{B_{r_*}(0)}$ lies in $M$. Put
\[
Z=(-s_*,s_*)\times B_{r_*}(0),\qquad E_S=[0,S]\times\overline{B_{2S}(0)}\quad(S>0).
\]
If $S<s_*$ and $2S<r_*$ then $E_S\subset Z$, and $E_S$ is compact, hence closed in $\Mt$.

A point $x$ of $M$ in the chart box $[-\rho_0,\rho_0]\times\overline{B_{2\rho_0}(0)}$, which contains $Z$ and $\Delta$, is called \emph{aligned} if the timelike vector $\partial_s$ is future-directed at $x$ for the time orientation of $M$. Two timelike vectors are never orthogonal, so $g(\partial_s,\partial_t)$ is a continuous function without zeros on the part of $M$ in the box. Hence the set of aligned points of $M\cap Z$ and its complement in $M\cap Z$ are both open. At an aligned point the future-directed timelike vectors of $M$ are exactly the $\gt$-timelike vectors with $u>0$.

\begin{lemma}\label{lem:W}
Let $W$ be the set of points $(s,z)\in Z$ whose vertical segment $\{(s',z):\ s\le s'\le s_*\}$ lies in $M$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $W$ is open in $Z$ and contains $\sigma(s)$ for $0<s<s_*$.
\item Every point of $W$ is aligned, and $t\le B:=\max_\Delta t$ on $W$.
\item If $c:[0,1]\to Z$ is chart-future timelike and $c(0)\in W$, then $c([0,1])\subset W$, and $c$ is a future-directed timelike curve of $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The vertical segment of a point of $W$ is a compact subset of the open set $M$, so the segments of nearby points of $Z$ lie in $M$ too. The segment of $\sigma(s)$ is $\sigma([s,s_*])\subset M$.

(b) $\partial_s$ is timelike on the connected set $\Delta\subset M$ and is future-directed at $\sigma(s_*)$, where it equals $\sigma'(s_*)$. So it is future-directed on $\Delta$, and then along the vertical segment of each point $x\in W$, which is connected and ends on $\Delta$. Thus $x$ is aligned, and its segment is a future-directed timelike curve of $M$ from $x$ to $\Delta$, so $t(x)\le B$.

(c) Let $\lambda_*=\sup\{\lambda:\ c([0,\lambda])\subset W\}$; by (a), $\lambda_*>0$. For $\lambda<\lambda_*$, the curve $c|_{[0,\lambda]}$ runs through aligned points, so it is a future-directed timelike curve of $M$, and so is its concatenation with the vertical segment from $c(\lambda)$ to $\Delta$. Let $(t_1,x_1)=c(0)$. By (b) and \eqref{eq:speed}, every point of these concatenated curves lies in
\[
\mathcal K=\{(t,x)\in M:\ t_1\le t\le B,\ d_K(x_1,x)\le\tau(B)-\tau(t_1)\}.
\]
Closed bounded sets of the complete manifold $N_K$ are compact, so $\mathcal K$ is compact, hence closed in the Hausdorff space $\Mt$. Every point of the vertical segment of $c(\lambda_*)$ is a limit of points on the vertical segments of $c(\lambda)$, $\lambda\uparrow\lambda_*$, so it lies in $\mathcal K\subset M$. Thus $c(\lambda_*)\in W$. If $\lambda_*<1$, openness of $W$ contradicts the definition of $\lambda_*$. Hence $\lambda_*=1$ and $c([0,1])\subset W$.
\end{proof}

\begin{lemma}\label{lem:conf}
There is $S_0\in(0,\min\{s_*,r_*/2\})$ such that $\sigma(S)\in\cone(T_0)$ for $0<S<S_0$ and such that for all $0<s<S<S_0$ every future-directed timelike curve of $M$ from $\sigma(s)$ to $\sigma(S)$ is chart-future timelike and lies in $E_S$.
\end{lemma}

\begin{proof}
The first requirement can be met by Lemma~\ref{lem:limit}. Let $A=\sigma(s)$, $Q=\sigma(S)$, let $c_1$ be a future-directed timelike curve of $M$ from $A$ to $Q$, and let $c_0=\sigma|_{[s,S]}$. By Lemma~\ref{lem:cone}(a) both are graphs $T\mapsto(T,X_i(T))$ over $[T_A,T_Q]$ with $|X_i'|<1$. For $\lambda\in[0,1]$ let $c_\lambda$ be the graph of $(1-\lambda)X_0+\lambda X_1$. Since the open unit ball and the cone $\cone(T_0)$ are convex, each $c_\lambda$ is a graph in $\cone(T_0)$ with speed below $1$, hence a future-directed timelike curve of $M$ from $A$ to $Q$.

\emph{Claim.} If $c_\lambda\subset Z$, then $c_\lambda$ is chart-future timelike and $c_\lambda\subset E_S$. Indeed, $c_\lambda$ is a connected subset of $M\cap Z$ that contains the aligned point $A\in W$. As the aligned and the non-aligned points form two disjoint open subsets of $M\cap Z$, all points of $c_\lambda$ are aligned. So the tangents of $c_\lambda$, being future-directed in $M$, have $u>0$, and $c_\lambda$ is chart-future timelike with $|\dd z/\dd s|<2$. It runs from $(s,0)$ to $(S,0)$, so its points $(s',z)$ have $s\le s'\le S$ and $|z|<2(s'-s)\le2S$.

Let $\Lambda=\{\lambda\in[0,1]:\ c_\lambda\subset Z\}$. Then $0\in\Lambda$. $\Lambda$ is open in $[0,1]$, because $(\lambda,T)\mapsto c_\lambda(T)$ is continuous, $Z$ is open and $[T_A,T_Q]$ is compact. $\Lambda$ is closed: if $\lambda_k\in\Lambda$ and $\lambda_k\to\lambda$, then by the claim $c_{\lambda_k}\subset E_S$, and since $E_S$ is closed, $c_\lambda\subset E_S\subset Z$. Hence $\Lambda=[0,1]$, and the claim applies to $c_1$.
\end{proof}

\begin{corollary}\label{cor:agree}
Let $0<s<S<S_0$, $A=\sigma(s)$, $Q=\sigma(S)$, and let $q\in M$ satisfy $A\ll q$ and either $q\ll Q$ or $q=Q$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item every future-directed timelike curve of $M$ from $A$ to $q$ is chart-future timelike and lies in $E_S$; in particular $q\in E_S$ and $I(A,q)\subset E_S$;
\item every chart-future timelike curve in $Z$ that starts at $A$ lies in $M$ and is a future-directed timelike curve of $M$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Concatenate with a fixed future-directed timelike curve of $M$ from $q$ to $Q$ and apply Lemma~\ref{lem:conf}. (b) is Lemma~\ref{lem:W}(c), since $A\in W$.
\end{proof}

No global property of the extension has been used: only that $\Mt$ is Hausdorff (Lemmas~\ref{lem:limit}, \ref{lem:W}, \ref{lem:conf}), that $\iota(M)$ is open, that $\gt$ is continuous, and that $\tilde\gamma'(0)$ is timelike (Lemma~\ref{lem:chart}).

\section{Estimates in the chart}\label{sec:est}

\begin{lemma}\label{lem:diamondvol}
Let $v>0$ and let $(s_a,z_a),(s_b,z_b)\in\R\times\R^n$ with $|z_b-z_a|<v(s_b-s_a)$. The set of $(s',z)$ with $|z-z_a|<v(s'-s_a)$ and $|z_b-z|<v(s_b-s')$ has Lebesgue measure $c_n\,v^n\,\bigl[(s_b-s_a)^2-|z_b-z_a|^2/v^2\bigr]^{h}$.
\end{lemma}

\begin{proof}
The substitution $z=v\tilde z$ contributes the factor $v^n$ and turns the set into a Minkowski diamond whose tips have time separation $l=[(s_b-s_a)^2-|z_b-z_a|^2/v^2]^{1/2}$. Lorentz boosts preserve Lebesgue measure and map diamonds to diamonds, so we may assume the tips are $(0,0)$ and $(l,0)$. That diamond is $\{|\tilde z|<\min(s',l-s')\}$, of measure $2\int_0^{l/2}\omega_n\,s'^n\,\dd s'=c_n\,l^{n+1}$.
\end{proof}

In the setting of Corollary~\ref{cor:agree} write $q=(s_q,z_q)$ in the chart, $e=e(S)$, $L=L(S)$, $e'=e'(S)$, and
\[
B_+(s)=(s_q-s)^2-L^{-2}|z_q|^2,\qquad B_-(s)=(s_q-s)^2-L^{2}|z_q|^2 .
\]

\begin{lemma}\label{lem:chartbounds}
In the setting of Corollary~\ref{cor:agree}:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $d(A,q)^2\le(1+e)\,B_+(s)$ and $\vol I(A,q)\le(1+e')\,c_n\,L^n\,B_+(s)^h$;
\item if $B_-(s)>0$, then $d(A,q)^2\ge(1-e)\,B_-(s)$ and $\vol I(A,q)\ge(1-e')\,c_n\,L^{-n}\,B_-(s)^h$.
\end{enumerate}
\end{lemma}

\begin{proof}
All curves and sets below lie in $E_S$, which is contained in the box $|s|\le S$, $|z|\le2S$, so Lemma~\ref{lem:cones} applies with $e$ and $L$.

(a) By Corollary~\ref{cor:agree}(a) a future-directed timelike curve of $M$ from $A$ to $q$ can be written as $s'\mapsto(s',z(s'))$, $s\le s'\le s_q$, with $|z'|<L$. By Lemma~\ref{lem:cones} its length is at most $\sqrt{1+e}\int_s^{s_q}\sqrt{1-|z'|^2/L^2}\,\dd s'$. The function $w\mapsto\sqrt{1-|w|^2/L^2}$ is concave on $|w|\le L$, so by Jensen's inequality the integral is at most $(s_q-s)\sqrt{1-|z_q|^2/(L^2(s_q-s)^2)}=\sqrt{B_+(s)}$. For the volume: if $(s',z)\in I(A,q)$ there are future-directed timelike curves of $M$ from $A$ to $(s',z)$ and from there to $q$; they have chart speed below $L$, so $|z|<L(s'-s)$ and $|z_q-z|<L(s_q-s')$. By Lemma~\ref{lem:diamondvol} with $v=L$ this set has Lebesgue measure $c_nL^nB_+(s)^h$, and the density of the volume measure of $\gt$ is at most $1+e'$.

(b) If $B_-(s)>0$, the straight chart segment from $A$ to $q$ has speed below $1/L$, so it is chart-future timelike by Lemma~\ref{lem:cones}; it lies in $E_S\subset Z$ because $q\in E_S$. By Corollary~\ref{cor:agree}(b) it is a future-directed timelike curve of $M$, and by Lemma~\ref{lem:cones} its length is at least $\sqrt{1-e}\,\sqrt{B_-(s)}$. For the volume let $(s',z)$ satisfy $|z|<(s'-s)/L$ and $|z_q-z|<(s_q-s')/L$. The two straight segments from $A$ to $(s',z)$ and on to $q$ are chart-future timelike and lie in $E_S$, so by Corollary~\ref{cor:agree}(b) they are future-directed timelike curves of $M$ and $(s',z)\in I(A,q)$. By Lemma~\ref{lem:diamondvol} with $v=1/L$ this set has Lebesgue measure $c_nL^{-n}B_-(s)^h$, and the density is at least $1-e'$.
\end{proof}

\begin{proposition}\label{prop:limits}
Fix $0<S<S_0$, $Q=\sigma(S)$, and let $q\in M$ be such that $\sigma(s)\ll q$ for all small $s>0$ and either $q\ll Q$ or $q=Q$. Then $d(\sigma(s),q)$ and $\vol I(\sigma(s),q)$ do not decrease as $s$ decreases, and their limits $d_*(q)$ and $V_*(q)$ as $s\to0$ are finite and satisfy the inequalities of Lemma~\ref{lem:chartbounds} with $s=0$ \textup{(}part \textup{(b)} when $B_-(0)>0$\textup{)}.
\end{proposition}

\begin{proof}
For $s'<s$ we have $\sigma(s')\ll\sigma(s)$, so $I(\sigma(s),q)\subset I(\sigma(s'),q)$, and prefixing $\sigma|_{[s',s]}$ shows $d(\sigma(s'),q)\ge d(\sigma(s),q)$. The bounds of Lemma~\ref{lem:chartbounds} are continuous in $s$, and $B_-(0)>0$ implies $B_-(s)>0$ for small $s$.
\end{proof}

\begin{corollary}\label{cor:flatratio}
Let $c>0$. For every $\epsilon>0$ there is $S_\epsilon\in(0,S_0)$ such that for all $0<S<S_\epsilon$ and all $q$ as in Proposition~\ref{prop:limits} with $d_*(q)\ge cS$,
\[
\Bigl|\frac{V_*(q)}{c_n\,d_*(q)^{n+1}}-1\Bigr|<\epsilon .
\]
This applies in particular to $q=Q=\sigma(S)$ with $c=1/2$: one has $d_*(Q)\ge\sqrt{1-e(S)}\,S\ge S/2$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:limits}, $(1+e)B_+(0)\ge c^2S^2$. Since $|z_q|\le2S$ and $L^2-L^{-2}=4e/(1-e^2)$,
\[
0\le B_+(0)-B_-(0)=|z_q|^2\,(L^2-L^{-2})\le\frac{16\,e}{1-e^2}\,S^2 .
\]
As $e=e(S)\to0$, for small $S$ we get $B_-(0)>0$ and $B_-(0)/B_+(0)\ge1-16e(1+e)/((1-e^2)c^2)$, which tends to $1$ uniformly in $q$. By Proposition~\ref{prop:limits}, with $n+1=2h$,
\[
\frac{(1-e')\,L^{-n}}{(1+e)^h}\Bigl(\frac{B_-(0)}{B_+(0)}\Bigr)^h\ \le\ \frac{V_*(q)}{c_n\,d_*(q)^{n+1}}\ \le\ \frac{(1+e')\,L^{n}}{(1-e)^h}\Bigl(\frac{B_+(0)}{B_-(0)}\Bigr)^h ,
\]
and both sides tend to $1$ as $S\to0$, uniformly in $q$. For $q=Q$ we have $z_q=0$, $s_q=S$, so $B_\pm(0)=S^2$, and $e\le1/4$.
\end{proof}

\section{The model quantities}\label{sec:model}

Let $e_1$ be a unit vector of $\R^n$. For $0\le\xi<1$ let $\mathcal X(\xi)$ be the set of maps $X:(0,1]\to\R^n$ that are piecewise $C^1$ on $[\epsilon,1]$ for every $\epsilon>0$, with $|X'|<1$ for all one-sided derivatives, $X(T)\to0$ as $T\to0$, and $X(1)=\xi e_1$. Put
\[
D_m(\xi)=\sup_{X\in\mathcal X(\xi)}\int_0^1T^m\sqrt{1-|X'(T)|^2}\,\dd T,\qquad
V_m(\xi)=\int_{\Diamond(\xi)}T^{m(n+1)}\,\dd T\,\dd X,
\]
where $\Diamond(\xi)=\{(T,X):\ |X|<T,\ |\xi e_1-X|<1-T\}$, and
\[
R_{n,m}(\xi)=\frac{V_m(\xi)}{c_n\,D_m(\xi)^{n+1}} .
\]
For $m=0$ these are the Minkowski quantities: $D_0(\xi)=\sqrt{1-\xi^2}$, $V_0(\xi)=c_n(1-\xi^2)^h$ and $R_{n,0}\equiv1$.

\begin{lemma}\label{lem:D}
For $0\le\xi<1$ and $\delta=1-\xi$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\dfrac{\sqrt{1-\xi^2}}{m+1}\le D_m(\xi)\le\dfrac1{m+1}$, and $D_m(0)=\dfrac1{m+1}$;
\item $D_m(\xi)\le F_m(\lambda)-\lambda\xi$ for every $\lambda\ge0$, where $F_m(\lambda)=\int_0^1\sqrt{\sigma^{2m}+\lambda^2}\,\dd\sigma$;
\item $D_m(\xi)^2\le\dfrac{1-\xi^2}{b}$ and $D_m(\xi)^2\le\dfrac{2\delta}{b}$;
\item if $\delta<1/b$, then $D_m(\xi)^2\ge\dfrac{2\delta}{b}\Bigl(1-\dfrac{b\delta}{2}\Bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $X\in\mathcal X(\xi)$. It is $1$-Lipschitz, so $\int_0^1X'\,\dd T=\xi e_1$.

(a) The integrand is at most $T^m$, and $X(T)=\xi Te_1$ gives $\sqrt{1-\xi^2}/(m+1)$.

(b) For $|w|<1$ and $0<T\le1$, by the Cauchy--Schwarz inequality in $\R^2$,
$T^m\sqrt{1-|w|^2}+\lambda w_1\le T^m\sqrt{1-w_1^2}+\lambda|w_1|\le\sqrt{T^{2m}+\lambda^2}$. Put $w=X'(T)$ and integrate.

(c) By the Cauchy--Schwarz inequality and $\int_0^1T^{2m}\dd T=1/b$, the square of the integral is at most $b^{-1}\int_0^1(1-|X'|^2)\,\dd T$. By Jensen's inequality $\int_0^1|X'|^2\ge\xi^2$, and $1-\xi^2\le2\delta$.

(d) Take $X(T)=(T-\delta T^b)e_1$, so $X'=(1-b\delta T^{2m})e_1$, which has norm below $1$ when $b\delta<1$, and $X(1)=\xi e_1$. Then $1-|X'|^2=2b\delta T^{2m}(1-b\delta T^{2m}/2)\ge2b\delta T^{2m}(1-b\delta/2)$, and the integral is at least $\sqrt{2b\delta(1-b\delta/2)}\int_0^1T^{2m}\dd T$.
\end{proof}

\begin{lemma}\label{lem:V}
For $n\ge2$, $0\le\xi<1$ and $\delta=1-\xi$,
\begin{align*}
V_m(\xi)&=\frac{\omega_{n-1}}{2}\,(1-\xi^2)^h\,J_m(\delta),\\
J_m(\delta)&=\int_0^1\!\!\int_0^1\Bigl(\frac{\delta w+(2-\delta)t}{2}\Bigr)^{2mh}\min\{wt,(1-w)(1-t)\}^{h-1}\,\dd w\,\dd t .
\end{align*}
Moreover $J_0=\Be(h,h)/h$ and $\omega_{n-1}\Be(h,h)/(2h)=c_n$, where $\Be(x,y)=\int_0^1t^{x-1}(1-t)^{y-1}\dd t$.
\end{lemma}

\begin{proof}
Write $X=(X_1,X_\perp)$ with $X_\perp\in\R^{n-1}$ and put $T-X_1=\delta w$, $T+X_1=(2-\delta)t$. The two conditions defining $\Diamond(\xi)$ read $|X_\perp|^2<(T-X_1)(T+X_1)$ and $|X_\perp|^2<(\delta-(T-X_1))((2-\delta)-(T+X_1))$ together with $0<w,t<1$; that is, $|X_\perp|^2<\delta(2-\delta)\min\{wt,(1-w)(1-t)\}$. The ball of that radius in $\R^{n-1}$ has volume $\omega_{n-1}[\delta(2-\delta)\min\{\cdot\}]^{h-1}$, $\dd T\,\dd X_1=\frac12\delta(2-\delta)\,\dd w\,\dd t$, $T=(\delta w+(2-\delta)t)/2$, and $\delta(2-\delta)=1-\xi^2$. For fixed $t$, $\int_0^1\min\{wt,(1-w)(1-t)\}^{h-1}\dd w=[t(1-t)]^{h-1}/h$, on splitting at $w=1-t$; this gives $J_0$. The last identity follows by comparing with $V_0(\xi)=c_n(1-\xi^2)^h$ (Lemma~\ref{lem:diamondvol}).
\end{proof}

\begin{lemma}[The null limit]\label{lem:null}
For $n\ge2$ and $m>0$,
\[
\lim_{\xi\to1}R_{n,m}(\xi)=\ell(n,m):=\frac{b^h\,\Be(bh,h)}{\Be(h,h)}\ >\ 1 .
\]
For $n=3$, $\ell(3,m)=3(2m+1)/(4m+3)$. For $n=1$ the same expression equals $1$.
\end{lemma}

\begin{proof}
The integrand of $J_m(\delta)$ is at most $1$ and converges pointwise, as $\delta\to0$, to $t^{2mh}\min\{wt,(1-w)(1-t)\}^{h-1}$. By dominated convergence and the $w$-integral computed above, $J_m(\delta)\to h^{-1}\int_0^1t^{2mh+h-1}(1-t)^{h-1}\dd t=\Be(bh,h)/h$. With Lemma~\ref{lem:V}, $V_m(\xi)=c_n(1-\xi^2)^h\bigl(\Be(bh,h)/\Be(h,h)+o(1)\bigr)$. By Lemma~\ref{lem:D}(c),(d), $D_m(\xi)^{n+1}=(2\delta/b)^h(1+o(1))$, and $(1-\xi^2)^h=(2\delta)^h(1+o(1))$. This gives the limit. For the inequality substitute $y=t^b$:
\[
b^h\,\Be(bh,h)=\int_0^1y^{h-1}\bigl[b\,(1-y^{1/b})\bigr]^{h-1}\dd y .
\]
For $b>1$ the function $y\mapsto y^{1/b}$ is strictly concave with derivative $1/b$ at $y=1$, so $y^{1/b}<1+(y-1)/b$, that is $b(1-y^{1/b})>1-y$ for $0<y<1$. Since $h-1>0$ for $n\ge2$, the integral exceeds $\int_0^1y^{h-1}(1-y)^{h-1}\dd y=\Be(h,h)$. For $n=3$: $h=2$, $\Be(2,2)=1/6$, $\Be(2b,2)=1/(2b(2b+1))$. For $n=1$: $h=1$ and $b\,\Be(b,1)=1$.
\end{proof}

Next we relate $d_*$ and $V_*$ to the model. Recall $\bar\varepsilon$ from Lemma~\ref{lem:flat}(iii) and $O=(0,0)$.

\begin{proposition}\label{prop:model}
Let $0<S<S_0$, $Q=\sigma(S)$, and let $q=(T_q,X_q)\in\cone(T_0)$ satisfy either $q=Q$ or $|X_Q-X_q|<T_Q-T_q$. Then $q$ is as in Proposition~\ref{prop:limits}, and with $\xi_q=|X_q|/T_q$ and $\bar\varepsilon=\bar\varepsilon(T_Q)$,
\begin{align*}
(1-\bar\varepsilon)\,\kappa\,T_q^{m+1}D_m(\xi_q)\ &\le\ d_*(q)\ \le\ (1+\bar\varepsilon)\,\kappa\,T_q^{m+1}D_m(\xi_q),\\
(1-\bar\varepsilon)^{n+1}\kappa^{n+1}T_q^{(m+1)(n+1)}V_m(\xi_q)\ &\le\ V_*(q)\ \le\ (1+\bar\varepsilon)^{n+1}\kappa^{n+1}T_q^{(m+1)(n+1)}V_m(\xi_q).
\end{align*}
\end{proposition}

\begin{proof}
Since $\sigma(s)\to O$ in the coordinates $(T,X)$ and $|X_q|<T_q$, Lemma~\ref{lem:cone}(b) gives $\sigma(s)\ll q$ for small $s$, and $q\ll Q$ unless $q=Q$. All points involved lie in $\cone(T_Q)$, where $(1-\bar\varepsilon)\kappa T^m\le\Omega\le(1+\bar\varepsilon)\kappa T^m$.

\emph{Volume.} By Lemma~\ref{lem:cone}(b) the sets $I(\sigma(s),q)$ increase, as $s\to0$, to $\{|X|<T,\ |X_q-X|<T_q-T\}$. By monotone convergence and Lemma~\ref{lem:cone}(c), $V_*(q)$ is the integral of $\Omega^{n+1}$ over this set. A rotation and the dilation by $T_q$ map $\Diamond(\xi_q)$ onto it, which gives $\int T^{m(n+1)}\dd T\,\dd X=T_q^{(m+1)(n+1)}V_m(\xi_q)$.

\emph{Length, upper bound.} By Lemma~\ref{lem:cone}, a future-directed timelike curve of $M$ from $\sigma(s)$ to $q$ is a graph $X(T)$, $T_{\sigma(s)}\le T\le T_q$, of length at most $(1+\bar\varepsilon)\kappa\int T^m\sqrt{1-|X'|^2}\,\dd T$. Prefix it with the graph of the curve $\sigma|_{(0,s]}$, which tends to $O$. After the rotation and dilation above, the result is an element of $\mathcal X(\xi_q)$, so the integral is at most $T_q^{m+1}D_m(\xi_q)$.

\emph{Length, lower bound.} Let $\hat X$ be the image of an element of $\mathcal X(\xi_q)$ under the rotation and dilation, so that $\hat X$ is a graph over $(0,T_q]$ from $O$ to $q$, and let $0<\epsilon_1<T_q$. The point $P=(\epsilon_1,\hat X(\epsilon_1))$ has $|\hat X(\epsilon_1)|<\epsilon_1$, so $\sigma(s)\ll P$ for small $s$ by Lemma~\ref{lem:cone}(b). A curve from $\sigma(s)$ to $P$ followed by $\hat X|_{[\epsilon_1,T_q]}$ has length at least
\[
(1-\bar\varepsilon)\,\kappa\Bigl(\int_0^{T_q}T^m\sqrt{1-|\hat X'|^2}\,\dd T-\frac{\epsilon_1^{m+1}}{m+1}\Bigr).
\]
Let $s\to0$, then $\epsilon_1\to0$, and take the supremum over $\hat X$.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

For $0<S<S_0$ let $Q=\sigma(S)=(T_Q,X_Q)$ and $\xi_Q(S)=|X_Q|/T_Q<1$. Recall that $T_Q\to0$ and hence $\bar\varepsilon(T_Q)\to0$ as $S\to0$.

\begin{proposition}\label{prop:onediamond}
$R_{n,m}(\xi_Q(S))\to1$ as $S\to0$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:flatratio} with $q=Q$, $V_*(Q)/(c_nd_*(Q)^{n+1})\to1$. By Proposition~\ref{prop:model} with $q=Q$, this quotient lies between $(1-\bar\varepsilon)^{n+1}(1+\bar\varepsilon)^{-(n+1)}R_{n,m}(\xi_Q)$ and $(1+\bar\varepsilon)^{n+1}(1-\bar\varepsilon)^{-(n+1)}R_{n,m}(\xi_Q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Step 1: the curve does not become lightlike.} If $\xi_Q(S_k)\to1$ along a sequence $S_k\to0$, then $R_{n,m}(\xi_Q(S_k))\to\ell(n,m)>1$ by Lemma~\ref{lem:null}, contradicting Proposition~\ref{prop:onediamond}. Hence there are $\eta\in(0,1]$ and $S_1\in(0,S_0)$ with
\[
\xi_Q(S)\le1-\eta\qquad(0<S<S_1).
\]

\emph{Step 2: the second end point.} By Lemma~\ref{lem:null} fix $\xi\in(0,1)$ with $R_{n,m}(\xi)>1$, and put $\alpha=\eta/3$. For $0<S<S_1$ let $q=q(S)$ be the point of $\cone(T_0)$ with coordinates
\[
(T_q,X_q)=(\alpha T_Q,\ \alpha T_Q\,\xi\,e_1).
\]
Then $|X_q|<T_q$ and
\[
|X_Q-X_q|\le(1-\eta)T_Q+\alpha\xi T_Q<(1-\alpha)T_Q=T_Q-T_q ,
\]
because $\alpha(1+\xi)<2\alpha<\eta$. So Proposition~\ref{prop:model} applies to $q$, with $\xi_q=\xi$. Using Lemma~\ref{lem:D}(a) for $q$ and for $Q$,
\[
d_*(q)\ \ge\ (1-\bar\varepsilon)\,\kappa\,\alpha^{m+1}T_Q^{m+1}\,\frac{\sqrt{1-\xi^2}}{m+1}\ \ge\ \frac{1-\bar\varepsilon}{1+\bar\varepsilon}\,\alpha^{m+1}\sqrt{1-\xi^2}\;d_*(Q).
\]
For small $S$ we have $\bar\varepsilon\le1/3$, and $d_*(Q)\ge S/2$ by Corollary~\ref{cor:flatratio}. Hence
\[
d_*(q)\ge c\,S\qquad\text{with}\qquad c=\tfrac14\,\alpha^{m+1}\sqrt{1-\xi^2}>0 ,
\]
a constant that does not depend on $S$. By Corollary~\ref{cor:flatratio}, $V_*(q)/(c_nd_*(q)^{n+1})\to1$ as $S\to0$. By Proposition~\ref{prop:model} the same quotient is at least $(1-\bar\varepsilon)^{n+1}(1+\bar\varepsilon)^{-(n+1)}R_{n,m}(\xi)$, which tends to $R_{n,m}(\xi)>1$. This is a contradiction, so $\partial^-\iota(M)=\emptyset$.
\end{proof}

The point $q(S)$ is chosen in the conformal coordinates of the model. Nothing is assumed about where it lies in the chart of the extension; the bound $d_*(q)\ge cS$ is what guarantees, through Corollary~\ref{cor:flatratio}, that its diamond is not degenerate there.

\section{The one-diamond test, radiation and dust}\label{sec:gap}

Proposition~\ref{prop:onediamond} is a necessary condition on any past boundary point and uses only the first five sections. If
\begin{equation}\label{eq:gap}
\inf_{0\le\xi<1}\bigl|R_{n,m}(\xi)-1\bigr|>0 ,
\end{equation}
it is violated, and Theorem~\ref{thm:main} follows for that pair $(n,m)$, for all three curvatures and all admissible scale factors, without Step~2. For $n=3$ and $m$ near $1/2$ this is the argument of \cite[Section~5]{G}, where the infimum for $m=1/2$ is computed exactly and equals $6/5$ \cite[Lemma~5.3]{G}. Theorem~\ref{thm:gap} states \eqref{eq:gap} with an explicit constant for radiation and dust, which lie outside the range of \cite{G}.

For $n=3$ we have $h=2$, $\omega_2=\pi$, $c_3=\pi/24$, and Lemma~\ref{lem:V} gives
\begin{align*}
R_{3,m}(\xi)&=\frac{12\,(1-\xi^2)^2\,W_m(\xi)}{D_m(\xi)^4},\\
W_m(\xi)&=\int_0^1\!\!\int_0^1\Bigl(\frac{(1-\xi)w+(1+\xi)t}{2}\Bigr)^{4m}\min\{wt,(1-w)(1-t)\}\,\dd w\,\dd t .
\end{align*}
When $4m$ is an integer, $W_m$ is a polynomial in $\xi$ with rational coefficients, and it is even because exchanging $w$ and $t$ exchanges $\xi$ and $-\xi$. Exact integration gives
\begin{align*}
W_1(\xi)&=\tfrac{33}{4480}+\tfrac{29}{6720}\,\xi^2+\tfrac{1}{4480}\,\xi^4,\\
W_2(\xi)&=\tfrac{1981}{1520640}+\tfrac{743}{380160}\,\xi^2+\tfrac{281}{253440}\,\xi^4+\tfrac{67}{380160}\,\xi^6+\tfrac{1}{304128}\,\xi^8 .
\end{align*}
All coefficients are non-negative, so $W_m$ is non-decreasing on $[0,1]$.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Let $m\in\{1,2\}$, $N=2000$, and for $0\le i<N$ let $x_0=i/N$, $x_1=(i+1)/N$. For each $i$ choose a rational $\lambda_i\ge0$ and a rational $A_i\ge F_m(\lambda_i)$ with $A_i-\lambda_ix_0>0$. For $\xi\in[x_0,x_1]$, Lemma~\ref{lem:D}(b) gives $0<D_m(\xi)\le F_m(\lambda_i)-\lambda_i\xi\le A_i-\lambda_ix_0$, while $(1-\xi^2)^2\ge(1-x_1^2)^2$ and $W_m(\xi)\ge W_m(x_0)$. Hence
\[
R_{3,m}(\xi)\ \ge\ r_i:=\frac{12\,(1-x_1^2)^2\,W_m(x_0)}{(A_i-\lambda_ix_0)^4}\qquad(\xi\in[x_0,x_1]).
\]
Near $\xi=1$ we use Lemma~\ref{lem:D}(c) instead: $D_m(\xi)^4\le(1-\xi^2)^2/b^2$, so for $\xi\ge i_0/N$,
\[
R_{3,m}(\xi)\ \ge\ 12\,b^2\,W_m(\xi)\ \ge\ 12\,b^2\,W_m(i_0/N).
\]
Therefore $R_{3,m}\ge\min\{r_0,\dots,r_{i_0-1},\,12b^2W_m(i_0/N)\}$ on $[0,1)$ for every $i_0$.

The program \texttt{cert.py} evaluates these numbers in exact rational arithmetic. The values $\lambda_i$ are obtained from a floating-point guess and rounded to multiples of $1/400$; their only role is to make the bound good, and any $\lambda_i\ge0$ is admissible. The bound $A_i$ is the trapezoidal sum with $1000$ panels for $\int_0^1\sqrt{\sigma^{2m}+\lambda_i^2}\,\dd\sigma$, with every square root rounded up to $25$ decimal places by integer arithmetic; it is an upper bound because for $m\ge1$ the integrand is convex in $\sigma$ (its second derivative has the sign of $4m(m-1)\sigma^{4m-2}+4m(2m-1)\sigma^{2m-2}\lambda^2\ge0$). The program finds, with $i_0=1930$ for $m=1$ and $i_0=1905$ for $m=2$,
\[
R_{3,1}\ \ge\ 1.250458,\qquad R_{3,2}\ \ge\ 1.236061 ,
\]
and verifies by exact comparison of rational numbers that both bounds exceed $6/5$.
\end{proof}

\begin{remark}
The true infima are slightly larger. For $m=1$ the infimum is the null limit $\ell(3,1)=9/7$, which is not attained; for $m=2$ a floating-point computation gives about $1.2374$ near $\xi=0.42$, below $\ell(3,2)=15/11$. These two statements are numerical and are not used.
\end{remark}

The same program run for other exponents with $4m$ even (\texttt{cert\_more.py}, which uses the midpoint rule when $m=1/2$, where the integrand is concave) gives Table~\ref{tab:gap}. Only the rows $m=1$ and $m=2$ enter a theorem of this paper, and only for those rows was the program rebuilt independently by a referee.

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
$p$ & $m$ & certified lower bound for $\inf R_{3,m}$ & null limit $\ell(3,m)$\\
\midrule
$1/3$ & $1/2$ & $1.185988$ & $6/5$\\
$1/2$ & $1$ & $1.250458$ & $9/7$\\
$3/5$ & $3/2$ & $1.281766$ & $4/3$\\
$2/3$ & $2$ & $1.236061$ & $15/11$\\
$5/7$ & $5/2$ & $1.172724$ & $18/13$\\
$3/4$ & $3$ & $1.115411$ & $7/5$\\
$7/9$ & $7/2$ & $1.067807$ & $24/17$\\
$4/5$ & $4$ & $1.029195$ & $27/19$\\
\bottomrule
\end{tabular}
\caption{Lower bounds for $\inf_{[0,1)}R_{3,m}$ from exact rational arithmetic ($n=3$).}\label{tab:gap}
\end{table}

\begin{remark}[The one-diamond test fails for large exponents]\label{rem:fail}
The bounds in Table~\ref{tab:gap} decrease towards $1$ as $p$ grows, and \eqref{eq:gap} in the form $\inf R_{3,m}>1$ is false for $p=9/10$. Indeed, by Lemma~\ref{lem:D}(a), $D_m(0)=1/(m+1)$, and $\Diamond(0)=\{|X|<\min(T,1-T)\}$, so for $n=3$ and $m=9$
\[
R_{3,9}(0)=\frac{10^4\cdot\frac{4\pi}{3}}{\pi/24}\Bigl(\int_0^{1/2}T^{39}\,\dd T+\int_{1/2}^1T^{36}(1-T)^3\,\dd T\Bigr)
<320000\Bigl(\frac{2^{-40}}{40}+\Be(37,4)\Bigr)<0.876 ,
\]
using $\Be(37,4)=6/(37\cdot38\cdot39\cdot40)$. On the other hand $\ell(3,9)=19/13>1$. So $R_{3,9}-1$ takes both signs, and the comoving direction $\xi=0$ alone does not exclude an extension. This is why the second end point of Section~\ref{sec:proof} is needed. That the comoving ratio drops below the Minkowski value for exponents close to $1$ was proved by Le \cite[Theorem~1.8]{Le2}; the computation above is an explicit instance.
\end{remark}

\section{Checks against known cases, the corollary, and limits}\label{sec:checks}

\paragraph{One space dimension.} For $n=1$ Lemma~\ref{lem:V} does not apply, but directly $V_m(\xi)=\tfrac12(1-\xi^2)\int_0^1\!\!\int_0^1\bigl(\tfrac{\delta w+(2-\delta)t}{2}\bigr)^{2m}\dd w\,\dd t=\tfrac{\delta}{b}(1+o(1))$ as $\delta=1-\xi\to0$, and with $c_1=\tfrac12$ and Lemma~\ref{lem:D}(c),(d) this gives $R_{1,m}(\xi)\to1$ as $\xi\to1$. So Step~1 of Section~\ref{sec:proof} yields no contradiction: the curve is allowed to become lightlike in the conformal picture, and then there is no $\eta$ with which to start Step~2. The ratio itself is not trivial for $n=1$; for instance $R_{1,m}(0)=(m+1)(2-4^{-m})/(2m+1)>1$ for $m>0$. This is as it must be, because the two-dimensional models are continuously extendible. For $a(t)=t^p$ on $(0,\infty)\times\R$ put $\Sigma=\int_0^ta$ and $X=x-\tau$. Then $g=2\,\dd\Sigma\,\dd X+a^2\dd X^2$, where $a$ is a continuous function of $\Sigma$ that tends to $0$ as $\Sigma\to0$. Setting the coefficient of $\dd X^2$ equal to $0$ for $\Sigma\le0$ gives a continuous Lorentzian metric on $\R^2$, and the curves $X=X_0-\Sigma$ are timelike near $\Sigma=0$ and reach the new region. This is the extension of \cite[Section~3.2]{GL}; see also \cite[Section~1.2]{S23}.

\paragraph{Minkowski space.} For $p=0$, $m=0$, $b=1$, and $R_{n,0}\equiv1$: no contradiction, as it must be.

\paragraph{No particle horizon.} For $p\ge1$ the conformal time diverges at $t=0$ and Lemma~\ref{lem:tau} fails; the method does not apply. This is consistent with the Milne-like extensions of \cite{GL}.

\subsection*{Proof of Corollary \ref{cor:full}}\label{sec:full}

Let $\iota:M\to\Mt$ be a $C^0$-extension. By \cite[Lemma~1.8]{S23}, $\partial^+\iota(M)\cup\partial^-\iota(M)\neq\emptyset$, and by Theorem~\ref{thm:main}, $\partial^-\iota(M)=\emptyset$. It remains to see that $\partial^+\iota(M)=\emptyset$. The spacetime $(M,g)$ is globally hyperbolic \cite[Section~1.1]{S23} and $g$ is of class $C^2$. Theorem~3.6 of \cite{GLS} says that such a spacetime, if it is future timelike geodesically complete, has empty future boundary in every $C^0$-extension. In \cite{GLS} an extension is by definition connected, paracompact and time-orientable, and the curve that defines the future boundary is future directed in the extension. Definition~\ref{def:ext} assumes none of this, so we first reduce to that case. Suppose $\tilde p\in\partial^+\iota(M)$, and let $\tilde\gamma:[-1,0]\to\Mt$ be a smooth timelike curve with $\tilde\gamma(0)=\tilde p$, $\tilde\gamma([-1,0))\subset\iota(M)$ and $\iota^{-1}\circ\tilde\gamma|_{[-1,0)}$ future directed. Let $\pi:\widehat M\to\Mt$ be the time-orientation double cover: its points are the pairs $(q,o)$, where $q\in\Mt$ and $o$ is one of the two components of the set of $\gt$-timelike vectors at $q$. It is a Hausdorff manifold with the continuous Lorentzian metric $\pi^*\gt$, and it is time-oriented by declaring $o$ to be the future cone at $(q,o)$. The map $\hat\iota$ that sends $x\in M$ to the pair formed by $\iota(x)$ and the image under $\dd\iota$ of the future cone of $M$ at $x$ is a smooth isometric embedding of $M$ into $\widehat M$ that preserves the time orientation. The lift $\hat\gamma$ of $\tilde\gamma$ that starts at $\hat\iota(\iota^{-1}(\tilde\gamma(-1)))$ equals $\hat\iota\circ\iota^{-1}\circ\tilde\gamma$ on $[-1,0)$, so it is a smooth future-directed timelike curve, and its end point $\hat p=\hat\gamma(0)$ is not in $\hat\iota(M)$, because $\pi(\hat p)=\tilde p\notin\iota(M)$. Let $\widehat U$ be a connected coordinate neighbourhood of $\hat p$. Then $M'=\hat\iota(M)\cup\widehat U$ is a connected, Hausdorff, second countable, time-oriented open subset of $\widehat M$, so $(M',\pi^*\gt)$ is a $C^0$-extension of $(M,g)$ in the sense of \cite{GLS}, and $\hat p$ lies in its future boundary. Hence by \cite[Theorem~3.6]{GLS} it suffices that $(M,g)$ is future timelike geodesically complete. For $n=3$ and smooth $a$ this is shown in the proof of \cite[Theorem~3.5]{S20}, and the chain of implications is described in \cite[Section~1.2]{S23}. For completeness we give the computation for all $n$ and $C^2$ scale factors. Let $\lambda\mapsto(t(\lambda),x(\lambda))$, $0\le\lambda<\lambda_*$, be a future-directed timelike geodesic parametrised by proper time, with maximal domain. The geodesic equation gives $\nabla^{h_K}_{x'}x'=-2(a'/a)\,t'\,x'$, hence $a^4h_K(x',x')=c^2$ is constant, and $-t'^2+a^2h_K(x',x')=-1$ gives $t'=\sqrt{1+c^2/a^2}\ge1$. So $t$ increases to a limit $t_*\le\infty$ and
\[
\lambda_*=\int_{t(0)}^{t_*}\frac{a}{\sqrt{a^2+c^2}}\,\dd t .
\]
If $\lambda_*<\infty$ and $t_*<\infty$, then $a$ is bounded below on $[t(0),t_*]$, so $t'$ and $|x'|_{h_K}=c/a^2$ are bounded and the geodesic and its velocity stay in a compact set; then it can be continued beyond $\lambda_*$, a contradiction. If $t_*=\infty$, then $\lambda_*=\infty$, because $a/\sqrt{a^2+c^2}\ge\min(1,1/c)\,a/\sqrt{a^2+1}$ (with $1/c$ read as $\infty$ if $c=0$) and the integral of the right-hand side over $[t(0),\infty)$ diverges by assumption. Finally, $a\mapsto a/\sqrt{a^2+1}$ is increasing, so the assumption holds when $a$ is bounded away from $0$ for large $t$. \qed

\subsection*{Proof of Corollary \ref{cor:friedmann}}

Put $\beta=(1+3w_1)/2>0$. Multiplying \eqref{eq:friedmann} by $a^{2\beta}$ gives
\[
a^{2\beta}a'^2=C_1+\sum_{i\ge2}C_i\,a^{3(w_1-w_i)}-K\,a^{2\beta}+\frac{\Lambda}{3}\,a^{2\beta+2},
\]
and every exponent of $a$ on the right is positive. Since $a(t)\to0$, the right-hand side tends to $C_1>0$ as $t\to0^+$. Hence $a'$ has no zero on some interval $(0,t_1)$; as $a>0$ and $a\to0$ at $0$, it is positive there, and $a^\beta a'\to\sqrt{C_1}$. The function $u=a^{\beta+1}$ is $C^1$ on $(0,t_1)$, tends to $0$ at $0$, and $u'=(\beta+1)a^\beta a'\to(\beta+1)\sqrt{C_1}$. By the mean value theorem $u(t)/t\to(\beta+1)\sqrt{C_1}$. Since $1/(\beta+1)=p$, this is $a(t)/t^p\to(\sqrt{C_1}/p)^p$, and $0<p<1$ because $\beta>0$. Theorem~\ref{thm:main}, in the form of Remark~\ref{rem:interval}, gives past $C^0$-inextendibility.

For the last statement let first $t_{\max}=\infty$. Write $F(a)$ for the right-hand side of \eqref{eq:friedmann}. Since $a^{2\beta}F(a)\to C_1>0$ as $a\to0$, there is $a_1>0$ with $\mu:=\inf_{(0,a_1]}F>0$. We claim that $a'(t)>0$ whenever $a(t)<a_1$. Suppose not. As $a'(t)^2=F(a(t))\ge\mu$ at such points, there is $t_2$ with $a(t_2)<a_1$ and $a'(t_2)<0$. Let $t_3\le\infty$ be the supremum of the $t\ge t_2$ such that $a'<0$ on $[t_2,t)$. On $[t_2,t_3)$ the function $a$ decreases, so $a<a_1$ and $a'\le-\sqrt\mu$ there. If $t_3<\infty$ then $a'(t_3)=0$ and $a(t_3)<a_1$, which is impossible; if $t_3=\infty$ then $a$ becomes negative, which is also impossible. This proves the claim. Now fix $t_1$ with $a(t_1)<a_1$. If $a(t)<a(t_1)$ for some $t>t_1$, let $t_m\in(t_1,t]$ be a point where $a$ attains its minimum over $[t_1,t]$. Then $a(t_m)<a_1$ and $a'(t_m)\le0$, contradicting the claim. Hence $a\ge a(t_1)>0$ on $[t_1,\infty)$, and Corollary~\ref{cor:full} applies.

Let now $t_{\max}<\infty$ and $a(t)\to0$ as $t\to t_{\max}$. The function $\check a(t)=a(t_{\max}-t)$ is again a $C^2$ solution of \eqref{eq:friedmann} on $(0,t_{\max})$ that tends to $0$ as $t\to0^+$, so by what has been proved the FLRW spacetime $(\check M,\check g)$ built from $\check a$ is past $C^0$-inextendible. The map $\Theta(t,x)=(t_{\max}-t,x)$ is an isometry of $(M,g)$ onto $(\check M,\check g)$ that reverses the time orientation. Let $\iota:M\to\Mt$ be a $C^0$-extension. Then $\partial^-\iota(M)=\emptyset$ by the first part. If $\tilde p\in\partial^+\iota(M)$, with a curve $\tilde\gamma:[-1,0]\to\Mt$ as in the proof of Corollary~\ref{cor:full}, then the curve $s\mapsto\tilde\gamma(-s)$, $0\le s\le1$, shows that $\tilde p$ is a past boundary point of the extension $\iota\circ\Theta^{-1}$ of $(\check M,\check g)$, which is impossible. So $\partial^+\iota(M)=\emptyset$ as well, and this contradicts \cite[Lemma~1.8]{S23}. \qed

\paragraph{What is not shown.} Theorem~\ref{thm:main} concerns the past boundary in the sense of Definition~\ref{def:past}. The future boundary enters only through the quoted results used in Corollary~\ref{cor:full} and through the time reversal in the proof of Corollary~\ref{cor:friedmann}. Theorem~\ref{thm:main} says nothing about scale factors that are not asymptotic to a power $t^p$ with $0<p<1$, about quotients of the space forms, or about anisotropic or inhomogeneous models. In particular Corollary~\ref{cor:friedmann} concerns exactly homogeneous and isotropic solutions; whether the conclusion survives perturbations of the metric near the big bang is not addressed here (for $n=3$, flat slices and exponents near $p=1/3$, a conformal factor that varies in space is covered by \cite[Proposition~5.1]{G}). It does not classify the exponents for which the one-diamond test \eqref{eq:gap} holds. The statement that $\inf R_{3,2}$ is about $1.2374$ and the entries of Table~\ref{tab:gap} other than $m=1,2$ were not independently refereed.

\paragraph{Status of the verification.} The proofs were produced and checked by AI systems as described in Section~\ref{sec:method}. No human expert has read them. Theorems~\ref{thm:main} and~\ref{thm:gap} are machine-checked in Lean against formal statements, by proofs different from the ones printed here (Section~\ref{sec:lean}); the remaining results are not formalised. The author would be grateful for reports of errors.

\end{document}